\newcommand{\zenododoi}{10.5281/zenodo.25553788}
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{newtxtext}
\usepackage{newtxmath}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\detokenize{#1}}}
\hypersetup{pdftitle={Matchings in fractionally balanced tripartite hypergraphs: equality, non-monotonicity, and two cakes},
pdfauthor={Yu-Fan Wu, Wu-Sung Yao}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\bm}{\operatorname{bm}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\R}{\mathbb R}
\setlist{parsep=0pt}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.6ex \@plus .5ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother

\title{\vspace{-3.5em}Matchings in fractionally balanced tripartite hypergraphs:\\ equality, non-monotonicity, and two cakes}
\author{Yu-Fan Wu\qquad Wu-Sung Yao\thanks{Corresponding author.}\\[4pt]
\small Department of Mechatronics Engineering, National Kaohsiung University of Science and Technology,\\
\small No.~1, Daxue Rd., Yanchao Dist., Kaohsiung City 824005, Taiwan\\
\small \texttt{i113102101@nkust.edu.tw}, \texttt{wsyao@nkust.edu.tw}}
\date{\vspace{-2.5em}}

\begin{document}
\maketitle

\begin{abstract}
Six speakers, six rooms and six time slots: if the acceptable triples (speaker, room, slot) admit a fractional timetable that uses all speakers, all rooms and all slots equally, then three talks can always be scheduled without a clash, and in general no more. We show that with \emph{five} speakers instead of six one can always schedule four. This answers a question of Aharoni, Berger, Briggs, Segal-Halevi and Zerbib. In general, let $\bm(a,b,c)$ be the largest matching size guaranteed in every tripartite hypergraph with sides of sizes $a,b,c$ that is fractionally balanced, that is, whose edges carry non-negative weights, not all zero, with constant degree on each side. Let $h=bc/(b+c)<a$. It is known that $\bm(a,b,c)\ge\lceil h\rceil$. We show that if $h$ is an integer, then $\bm(a,b,c)=h$ if and only if $b=c=2h$ and $a-h$ divides $h$, and we describe all hypergraphs that attain equality. So $\bm$ is not monotone: enlarging a side can lower the guarantee. As an application, if $n\ge3$ people share two cakes, then under the usual assumptions each cake can be cut into $2n-2$ pieces so that everybody gets one piece of each cake, in a combination that he or she accepts. The best bound stated in the literature that we know of was $2n-1$ pieces of each cake; the known lower bound on $\bm$ gives $2n-2$ and $2n-1$.
\end{abstract}


\section{Introduction}\label{sec:intro}

\paragraph{An example.} A conference has six rooms and six time slots. Each speaker names the pairs (room, slot) that he or she can accept. Suppose there is a \emph{fractional} timetable, that is, a system of non-negative weights on acceptable triples (speaker, room, slot), that uses all speakers equally, all rooms equally and all slots equally. How many talks can surely be scheduled for real, with no speaker, room or slot used twice? With six speakers one can guarantee three talks and no more. We show that with \emph{five} speakers, again used equally, one can always schedule four talks (Figure~\ref{fig:squares} shows that three and four, respectively, cannot be improved). The guarantee is better with fewer speakers. A question of the same kind arises when three receiving stations each report a list of arrival times of radio signals, and the measurements are to be grouped into consistent triples, one from each station, with no measurement used twice. This setting led us to the problem.

\paragraph{Definitions.} A tripartite hypergraph $H$ with sides $A,B,C$ is a set of triples (edges) in $A\times B\times C$. A \emph{matching} is a set of pairwise disjoint edges, and $\nu(H)$ is the largest size of a matching. A function $f\ge0$ on the edges, not identically zero, is \emph{balanced} if any two vertices of the same side have the same degree $\deg_f(v)=\sum_{e\ni v}f(e)$. The hypergraph is \emph{fractionally balanced} if it has a balanced function. Following Aharoni, Berger, Briggs, Segal-Halevi and Zerbib~\cite[Definition~1.2 and Notation~1.4]{ABBSZ2022}, $\bm(a,b,c)$ denotes the minimum of $\nu(H)$ over all fractionally balanced $H$ with $|A|=a$, $|B|=b$, $|C|=c$. It does not depend on the order of the arguments. The function $\bm$ was introduced for problems on dividing several cakes and for multidimensional KKM theorems.

It is natural to expect that $\bm$ grows with the sides. The authors of~\cite{ABBSZ2022} suspected that it does not, and asked about the smallest case that was open~\cite[Question~10.2]{ABBSZ2022}: ``Is it true that $\bm(6,6,5)=4$?'' Since $\bm(6,6,6)=3$, a positive answer refutes monotonicity.

\paragraph{Results.} Our main result decides when a known lower bound is attained.

\begin{theorem}\label{thm:main}
Let $a,b,c$ be positive integers, let $h=\dfrac{bc}{b+c}$, and suppose that $a>h$. Then $\bm(a,b,c)\ge\lceil h\rceil$ (this bound is known; see ``What was known'' below). If $h$ is an integer, then
\[
 \bm(a,b,c)=h\quad\Longleftrightarrow\quad b=c=2h\ \text{ and }\ (a-h)\mid h ,
\]
so $\bm(a,b,c)\ge h+1$ whenever the condition on the right fails.
\end{theorem}

Since $\bm$ is symmetric, the theorem can be applied with any of the three sides in the role of $a$. The hypothesis $a>h$ always holds when $a$ is the largest side, because $bc/(b+c)<\min(b,c)$; the bound is strongest when $b$ and $c$ are the two largest sides, provided that the smallest side still exceeds $h$.

For $(a,b,c)=(5,6,6)$ we have $h=3$, and $a-h=2$ does not divide $3$. So $\bm(5,6,6)\ge4$; the opposite inequality is known~\cite[Theorem~1.7]{ABBSZ2022}. For $a=6$ the difference $3$ divides $3$. The answer thus depends on a divisibility condition, not on size, and this is why $\bm$ can go down.

\begin{corollary}\label{cor:dip}
$\bm(6,6,5)=4$. More generally, for every integer $h\ge3$,
\[
 \bm(2h-1,2h,2h)=h+1,\qquad \bm(2h,2h,2h)=h,\qquad \bm(2h+1,2h,2h)=h+1 .
\]
\end{corollary}

The first equation fails for $h=2$: here $h-1$ divides $h$, and $\bm(3,4,4)=2$. It also fails for $h=1$, since $\bm(1,2,2)=1$. The second and the third equation hold for every $h\ge1$, by the same proof. For example, the values of $\bm(a,6,6)$ for $a=1,\dots,7$ are $1,2,3,3,4,3,4$; those for $a\le3$ follow from~\cite[Corollary~1.6(5)]{ABBSZ2022}. As an example with $b\ne c$, for $(b,c)=(3,6)$ we have $h=2$, so $\bm(a,3,6)=3$ for all $a\ge3$. Likewise $\bm(n,n,n^2-n)=n$ for $n\ge3$, since here $h=n-1$ and $b\ne c$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.7,every node/.style={font=\small}]
\newcommand{\gridframe}{%
 \node at (-0.45,3){$B$};\node at (3,6.4){$C$};
 \draw[gray!45,very thin] (0,0) grid (6,6);
 \foreach \k in {0,2,4}{\fill[gray!15] (\k,4-\k) rectangle (\k+2,6-\k);
   \draw[thin] (\k,5-\k)--(\k+2,5-\k) (\k+1,4-\k)--(\k+1,6-\k);
   \draw[very thick] (\k,4-\k) rectangle (\k+2,6-\k);}}
\begin{scope}
 \gridframe
 \node at (0.5,5.5){1};\node at (1.5,4.5){1};\node at (1.5,5.5){2};\node at (0.5,4.5){2};
 \node at (2.5,3.5){3};\node at (3.5,2.5){3};\node at (3.5,3.5){4};\node at (2.5,2.5){4};
 \node at (4.5,1.5){5};\node at (5.5,0.5){5};\node at (5.5,1.5){6};\node at (4.5,0.5){6};
 \node at (3,-0.6){(a) six colours: $\nu=3$};
\end{scope}
\begin{scope}[xshift=8.6cm]
 \gridframe
 \node at (0.5,5.5){1};\node at (1.5,4.5){1};\node at (1.5,5.5){2};\node at (0.5,4.5){2};
 \node at (2.5,3.5){3};\node at (3.5,2.5){3};\node at (3.5,3.5){4};\node at (2.5,2.5){4};
 \node at (4.5,1.5){5};\node at (5.5,0.5){5};\node at (5.5,1.5){1,3};\node at (4.5,0.5){2,4};
 \node at (3,-0.6){(b) five colours: $\nu=4$};
\end{scope}
\end{tikzpicture}
\caption{Rows are the vertices of $B$, columns those of $C$, and a number $x$ in a cell stands for the edge formed by $x\in A$ and the row and column of the cell; the numbers are called colours, and a cell with two numbers carries two edges. A matching picks numbers that are pairwise different and lie in different rows and different columns; so two picks in one of the squares with a heavy outline must be in opposite cells. (a) $|A|=6$, all weights $1/2$. Opposite cells carry the same number, so each square gives at most one edge. (b) $|A|=5$. The first two squares have weights $1/2$ and give at most one edge each; in the last square colour $5$ has weight $3/5$ in each of its two cells and the colours $1,2,3,4$ have weight $1/5$. Each row and column has degree $1$ and each colour has degree $6/5$. The matching number is $4$: take $1$, $4$, and then $3$ and $2$ in the last square.}
\label{fig:squares}
\end{figure}

We also describe the hypergraphs with $\nu(H)=h$ completely. We call the vertices of $A$ \emph{colours}, those of $B$ \emph{rows} and those of $C$ \emph{columns}. A \emph{square} consists of two rows and two columns. It has four \emph{cells} (row, column) and two \emph{diagonals}, each of them a pair of cells that share neither the row nor the column. A colour $x$ is \emph{available} in the cell $(y,z)$ if $(x,y,z)\in H$. In a \emph{binary tree} every node is either a leaf or has two children, a left and a right one; a single leaf is also a binary tree, which is needed only for inductions.

\begin{theorem}\label{thm:structure}
Let $a>h\ge1$ be integers and let $H$ be a fractionally balanced hypergraph with sides $A,B,C$ of sizes $a,2h,2h$. Then $\nu(H)=h$ if and only if the following two conditions hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt,topsep=2pt]
\item The rows and columns can be divided into $h$ disjoint squares such that for every edge $(x,y,z)$ of $H$ the cell $(y,z)$ belongs to one of these squares.
\item There are disjoint binary trees whose inner nodes are the $h$ squares of (a) and whose leaves are the $a$ colours, each occurring once, such that for every square $Q$ all colours available in at least one of the two cells of one diagonal of $Q$ are leaves below the left child of $Q$, and all colours available in at least one of the two cells of the other diagonal are leaves below the right child. (A leaf counts as below itself.)
\end{enumerate}
In this case there are $a-h$ trees, each with $h/(a-h)$ squares and $h/(a-h)+1$ colours, and in every cell of every square some colour is available.
\end{theorem}

The conditions concern all edges of $H$, also those that have weight zero in every balanced function. This is important for the application below. Figure~\ref{fig:tree} shows an example.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.6,every node/.style={font=\small}]
\begin{scope}
 \node at (-0.5,3){$B$};\node at (3,6.45){$C$};
 \draw[gray!45,very thin] (0,0) grid (6,6);
 \foreach \k in {0,2,4}{\fill[gray!15] (\k,4-\k) rectangle (\k+2,6-\k);
   \draw[thin] (\k,5-\k)--(\k+2,5-\k) (\k+1,4-\k)--(\k+1,6-\k);
   \draw[very thick] (\k,4-\k) rectangle (\k+2,6-\k);}
 \node at (0.5,5.5){1};\node at (1.5,4.5){1};\node at (1.5,5.5){2};\node at (0.5,4.5){2};
 \node at (2.5,3.5){3};\node at (3.5,2.5){3};\node at (3.5,3.5){4};\node at (2.5,2.5){4};
 \node at (4.5,1.5){1};\node at (5.5,0.5){2};\node at (5.5,1.5){3};\node at (4.5,0.5){4};
 \node at (6.6,5){$Q_1$};\node at (6.6,3){$Q_2$};\node at (6.6,1){$Q_3$};
\end{scope}
\begin{scope}[xshift=11.5cm,yshift=1cm]
 \node[draw,rectangle] (r) at (3,4) {$Q_3$};
 \node[draw,rectangle] (l) at (1,2) {$Q_1$};
 \node[draw,rectangle] (s) at (5,2) {$Q_2$};
 \node (1) at (0,0) {1};\node (2) at (2,0) {2};\node (3) at (4,0) {3};\node (4) at (6,0) {4};
 \draw (r)--(l) (r)--(s) (l)--(1) (l)--(2) (s)--(3) (s)--(4);
\end{scope}
\end{tikzpicture}
\caption{An extremal hypergraph for $(a,b,c)=(4,6,6)$, with $h=3$, and its tree. Rows, columns and numbers have the same meaning as in Figure~\ref{fig:squares}. The label at the right of two rows names the square in these rows. In the tree, the boxes are the squares and the numbers at the bottom are the colours. All weights are $1/2$, each row and column has degree $1$ and each colour has degree $3/2$. The square $Q_3$ can supply two edges, with colours $1,2$ or with colours $3,4$. But then $Q_1$ or $Q_2$, respectively, supplies none. So $\nu=3$. The example differs from the construction in Section~\ref{sec:proofs}, so the extremal hypergraphs for given $a,b,c$ need not be unique.}
\label{fig:tree}
\end{figure}

\paragraph{Two cakes.} Suppose that $n$ people have to work one shift on each of two days. The days can be cut into shifts in any way, independently of each other, and for every way of cutting, each person has a list of acceptable pairs (shift on day one, shift on day two). Shifts may be left over, but no shift can be given to two people. Into how many shifts must each day be cut so that everybody can be satisfied? In the literature the two days are called cakes. We show that $2n-2$ pieces of each cake are enough if $n\ge3$.

The precise setting is that of~\cite[Sections~6 and~7]{ABBSZ2022}. The two cakes are intervals of length $1$, cut into $b$ and $c$ consecutive pieces. Let $\Delta_{m-1}$ denote the simplex of all vectors in $\R^m$ with non-negative coordinates whose sum is $1$. A \emph{cut} is a point $\kappa=(\kappa',\kappa'')\in P=\Delta_{b-1}\times\Delta_{c-1}$ whose coordinates are the lengths of the pieces; a piece may have length $0$, and is then called empty. For every cut each person has a set of acceptable pairs $(j,k)$, where $j$ is a piece of the first cake and $k$ a piece of the second. There are two assumptions.
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=1pt,topsep=2pt]
\item (Closed preferences) For each person and each pair $(j,k)$ the set of cuts for which $(j,k)$ is acceptable is closed.
\item (Hungry people) For every cut each person accepts at least one pair of non-empty pieces.
\end{enumerate}
Let $\ad(n;b,c)$ be the largest $m$ such that, under these assumptions, there always is a cut for which some $m$ of the $n$ people can be given acceptable pairs, no piece being given to two people.

\begin{theorem}\label{thm:cake}
$\ad(n;2n-2,2n-2)=n$ for every $n\ge3$. That is, if $n\ge3$ people satisfy \textup{(i)} and \textup{(ii)} and each of the two cakes is cut into $2n-2$ pieces, then for a suitable cut every person can be given one piece of each cake, in a combination acceptable to him or her, such that no piece is given to two people.
\end{theorem}

The remaining $n-2$ pieces of each cake are left over. As in~\cite{ABBSZ2022}, a person may be given a pair that contains an empty piece, provided that he or she accepts it.

For three people this means four pieces of each cake. In this model neither of the two fours can be replaced by three, by~\cite[Theorem~8.2]{ABBSZ2022}, which gives $\ad(3;3,4)<3$. For $n=2$ the statement of Theorem~\ref{thm:cake} is false, since $\ad(2;2,2)=1$ by~\cite[Theorem~8.1]{ABBSZ2022}. For $n\ge4$ we do not know the smallest sufficient number of pieces.

It is known that $\ad(n;b,c)\ge\bm(n,b,c)$~\cite[Theorem~6.8]{ABBSZ2022}. This alone does not give Theorem~\ref{thm:cake}, because $\bm(n,2n-2,2n-2)=n-1$. The missing person is gained by a small perturbation of the degrees, which the extremal hypergraphs of Theorem~\ref{thm:structure} do not tolerate.

\paragraph{What was known.} \emph{The lower bound} in Theorem~\ref{thm:main} is not new. For $a\le b\le c$ with $c/b$ an integer it is part of~\cite[Theorem~1.5]{ABBSZ2022}. In general it follows, by the topological Hall theorem as in the proof of~\cite[Theorem~1.5]{ABBSZ2022}, from a degree-sum bound for matching complexes. Aharoni, Berger and Jo\'o state this degree-sum bound in~\cite[Theorem~4.7]{ABJ2026}, without proof, and attribute it to unpublished work of Berger; they attribute the version for simple graphs to Aharoni, Alon and Berger~\cite{AAB2016}. We give a self-contained weighted proof because we need it for the analysis of equality. The bound also gives the value $\bm(n,2n-2,2n-1)=n$ for $n\ge2$, which is asked for in~\cite[Question~4.2]{ABBSZ2022}, because $n-1<\frac{(2n-2)(2n-1)}{4n-3}<n$. This is our observation; the question is not mentioned in~\cite{ABJ2026}. For $n=3$ the value is $\bm(3,4,5)=3$, which is named in~\cite[Section~4]{ABBSZ2022} as the smallest open case.

\emph{Equality.} The ``if'' part of Theorem~\ref{thm:main}, with the construction that we recall in Section~\ref{sec:proofs}, and the bound $\bm(5,6,6)\le4$ are in~\cite[Theorem~1.7]{ABBSZ2022}. For $a=b=c=2h$ the extremal configuration was already known to be unique, by work of Haxell, Narins and Szab\'o~\cite{HNS2018}; see Haxell and Narins~\cite{HN2018}, who also prove a stability version. It consists of disjoint copies of the hypergraph in one square of Figure~\ref{fig:squares}(a). In~\cite{HN2018} this is stated for regular tripartite hypergraphs, in which edges may be repeated; for sides of equal size these are the balanced functions with integer values. What we add is the characterisation of equality for general $a,b,c$, that is, the necessity of $b=c=2h$ and of the divisibility condition, and the description in Theorem~\ref{thm:structure}, which includes the edges of weight zero.

\emph{Cakes.} For two people, two pieces of each cake are not enough, but two and three are (Cloutier, Nyman and Su~\cite{CNS2010}). For three people, Lebert, Meunier and Carbonneaux~\cite{LMC2013} proved that five pieces of each cake suffice, and $2n-1$ pieces of each cake suffice for $n$ people by~\cite[Corollary~1.6(4) and Theorem~6.8]{ABBSZ2022}. By the same theorem, the value of $\bm(n,2n-2,2n-1)$ above implies that $2n-2$ and $2n-1$ pieces suffice. On the other hand, $n$ and $2n-2$ pieces do not suffice~\cite[Theorem~8.2]{ABBSZ2022}. If each cake is cut into $n$ pieces, then among $2n-1$ people some $n$ can be satisfied (Nyman, Su and Zerbib~\cite{NSZ2020}; for a sparse version see~\cite{MZ2024}). A different model, in which the pieces given to one person must not overlap in time, is studied in~\cite{IM2025}.

\paragraph{Method and organisation.} An edge of $H$ becomes a coloured cell of a $b\times c$ grid, and a matching becomes a rainbow matching. In Section~\ref{sec:squares} we show, with an identity for quadratic forms, that a weighting without a rainbow matching of size $h+1$ lives on $h$ disjoint $2\times2$ squares. In Section~\ref{sec:colours} we count the colours of these squares, and in Section~\ref{sec:proofs} we prove Theorem~\ref{thm:main} and Corollary~\ref{cor:dip}. The trees are constructed in Section~\ref{sec:trees}, and Section~\ref{sec:cake} deals with the cakes. Some independent checks by computer are described in Appendix~\ref{sec:computer}.

\section{Coloured grids}\label{sec:grid}

Let $H$ be a hypergraph with sides $A,B,C$ of sizes $a,b,c$ and a balanced function $f$, and let $h=bc/(b+c)<a$. In Sections~\ref{sec:grid}, \ref{sec:squares} and~\ref{sec:proofs} we delete the edges with $f=0$. This does not increase $\nu$, and now $f>0$ on $H$. Scale $f$ so that its total weight is $2h$.

Let $G$ be the bipartite multigraph with sides $B$ (the rows) and $C$ (the columns) that has, for each edge $(x,y,z)$ of $H$, one edge $yz$ of colour $x$ and of weight $f(x,y,z)$. Edges with the same two ends and different colours are kept as different, \emph{parallel} edges. The \emph{load} of a row, a column or a colour is the total weight of its edges, that is, its degree in $H$. Every edge of $H$ meets each side once, so
\begin{equation}\label{eq:loads}
 \text{each row has load }\lambda=\tfrac{2h}{b},\quad \text{each column has load }\mu=\tfrac{2h}{c},\quad\text{each colour has load }\tfrac{2h}{a},\qquad\text{and}\quad \lambda+\mu=2 .
\end{equation}
In particular every colour, row and column has an edge. A matching of $H$ is the same as a \emph{rainbow} matching of $G$, that is, a matching whose edges have pairwise different colours. A square is \emph{full} if each of its four cells contains an edge of $G$.

\section{The squares}\label{sec:squares}

\begin{proposition}\label{prop:squares}
With $G$ and $h$ as in Section~\ref{sec:grid} ($h$ need not be an integer), let $k\le h$ be a non-negative integer and suppose that $G$ has no rainbow matching of size $k+1$. Then $k=h$ and $b=c=2h$, and the rows and columns can be divided into $h$ disjoint full squares such that every edge of $G$ lies in one of them.
\end{proposition}

The proof takes up the rest of this section. Jokers turn the assumption into the absence of a rainbow matching that uses all colours. Step~1 converts this into a linear equation $\partial\zeta=b_S$ that has no solution. Step~2 takes the part of $b_S$ that is orthogonal to the image of $\partial$, and Step~3 uses it to bound the total weight, by an identity for quadratic forms. Steps~4 and~5 read off the structure from the case of equality.

\paragraph{Jokers.} Let $d=a-k-1$. This is a non-negative integer, since $k\le h<a$. We add $d$ new points, called \emph{jokers}. For each joker and each colour we add one \emph{joker edge} of this colour, whose only end is the joker. The edges of $G$ are now called \emph{real} edges; they have two ends. Two different edges are in \emph{conflict} if they have a common end, and from here to the end of this section a \emph{matching} is any set of edges, real or joker edges, without conflicts. Its colours may repeat; if they do not, it is a rainbow matching, and the rainbow matchings without joker edges correspond to the matchings of $H$. A matching contains at most one edge at each joker. A rainbow matching of size $a$ would contain at most $d$ joker edges and so at least $k+1$ real ones. Hence there is no rainbow matching of size $a$.

\paragraph{Step 1: an equation without a solution.} For $p\ge0$ let $C_p$ be the real vector space generated by the sequences $(e_1,\dots,e_p)$ of edges that form a matching, with the relation that exchanging two entries changes the sign. Thus $C_p$ has a basis consisting of all matchings of size $p$, each written in one fixed order. For a set $S$ of colours let $C_p(S)$ be the subspace spanned by the matchings with colours in $S$. Define the linear map $\partial:C_p\to C_{p-1}$ by
\[
 \partial(e_1,\dots,e_p)=\sum_{i=1}^p(-1)^{i-1}(e_1,\dots,\widehat{e_i},\dots,e_p),
\]
where the hat means that the entry is left out. This is compatible with the relation, and $\partial\partial=0$, because two entries are left out in two orders with opposite signs. For $p=0$ put $\partial=0$. Note that $\partial(e)=(\,)$, the empty sequence.

Fix a linear order of the colours. Put $\zeta_\varnothing=(\,)$. For the non-empty sets $S=\{i_1<\dots<i_s\}\subseteq A$, in order of increasing size, try to choose $\zeta_S\in C_s(S)$ with
\begin{equation}\label{eq:zS}
 \partial \zeta_S=b_S,\qquad\text{where}\quad b_S=\sum_{j=1}^s(-1)^{j-1}\zeta_{S\setminus\{i_j\}} .
\end{equation}

\emph{This cannot succeed for all $S$.} Replace each edge in a sequence by its colour, and replace the sequence by $0$ if a colour occurs twice. This defines a linear map $\pi$ from $C_p$ to the space of formal combinations of sequences of $p$ distinct colours, with the same sign rule. There $\partial$ is defined by the same formula, and $\pi\partial=\partial\pi$. This is clear for sequences with distinct colours. If exactly two entries, the $i$th and the $j$th with $i<j$, have the same colour and there is no other repetition, then only the terms in which one of them is left out can survive. The two resulting colour sequences differ by moving one entry over $j-i-1$ others, so the terms are $(-1)^{i-1}(-1)^{j-i-1}\sigma$ and $(-1)^{j-1}\sigma$ for some $\sigma$, and their sum is $0$. In all other cases every term still has a repeated colour. Now suppose that all $\zeta_S$ have been found. We show $\pi(\zeta_S)=(i_1,\dots,i_s)$ by induction on $s$; this is true for $s=0$. As $\zeta_S$ uses only colours of $S$, we have $\pi(\zeta_S)=\gamma\,(i_1,\dots,i_s)$ for some $\gamma\in\R$. By induction and~\eqref{eq:zS}, $\gamma\,\partial(i_1,\dots,i_s)=\pi(b_S)=\partial(i_1,\dots,i_s)\ne0$, so $\gamma=1$. For $S=A$ this shows that $\zeta_A$ contains a matching with $a$ distinct colours, a contradiction.

So there is a set $S$ for which $\zeta_{S'}$ has been chosen for all proper subsets $S'$ of $S$, but~\eqref{eq:zS} has no solution. We fix this $S$ and put $s=|S|$ and $p=s-1$. From now on we consider only edges with colours in $S$. Then $b_S\in C_p(S)$ is not in $\partial C_{p+1}(S)$. But $\partial b_S=0$, since $\partial b_S$ is the sum of the terms $\pm \zeta_{S\setminus\{i,j\}}$, each occurring twice with opposite signs. If $s=1$, then $b_S=(\,)=\partial(e)$ for any edge $e$ of the colour in $S$. So $s\ge2$ and $p\ge1$.

\paragraph{Step 2: the function $u$.} Each real edge $e$ keeps its weight $w_e>0$. Each joker edge gets weight $2/s$. As the joker edges at one joker have $s$ colours, each joker has load $2$. Let $\ell(v)$ be the load of a point $v$, always counting only edges with colours in $S$. By~\eqref{eq:loads},
\begin{equation}\label{eq:two}
 \sum_{v\in e}\ell(v)\le2\quad\text{for every edge $e$,}\qquad
 W:=\sum_e w_e=\frac{2hs}a+2d .
\end{equation}
For a set $F$ of edges put $w_F=\prod_{e\in F}w_e$. Write $\eta(e_1,\dots,e_p)$ for the coefficient of $(e_1,\dots,e_p)$ in $\eta\in C_p(S)$; it changes sign when two entries are exchanged. Consider the inner product $\langle\eta,\theta\rangle=\sum_F\eta(F)\theta(F)/w_F$ on $C_p(S)$, where $F$ runs over the matchings of size $p$, each in one order. From now on let $\eta$ be the component of $b_S$ orthogonal to the subspace $\partial C_{p+1}(S)$. Then $\eta\ne0$, and $\partial\eta=0$ because $\partial b_S=0$ and $\partial\partial=0$. Put $u(F)=\eta(F)/w_F$ if $F$ is a matching, and $u(F)=0$ for all other sequences of $p$ edges, including those with a repeated edge. So $u$ changes sign when two entries are exchanged, and $u\ne0$. The two properties of $\eta$ say the following.
\begin{align}
 &\sum_{i=0}^p(-1)^iu(e_0,\dots,\widehat{e_i},\dots,e_p)=0 &&\text{for every matching }\{e_0,\dots,e_p\}\text{ of size }p+1, \label{eq:A}\\
 &\sum_e w_e\,u(e,N)=0 &&\text{for every set $N$ of $p-1$ edges.}\label{eq:B}
\end{align}
Here $u(e,N)$ is the value at the sequence that starts with $e$ and continues with $N$ in a fixed order. Indeed, the left side of~\eqref{eq:A} is $\langle\eta,\partial(e_0,\dots,e_p)\rangle=0$. If $N$ is a matching, then the left side of~\eqref{eq:B} multiplied by $w_N$ is the coefficient of $N$ in $\partial\eta=0$; if $N$ is not a matching, all terms are $0$.

\paragraph{Step 3: an identity.} Let $T=\{e_0,\dots,e_p\}$ be any set of $p+1$ edges, and let $\Delta(T)$ be the left side of~\eqref{eq:A}. Its sign depends on the order of $T$, but $\Delta(T)^2$ does not. Put $\|u\|^2=\sum_Fw_Fu(F)^2>0$, where $F$ runs over all sets of $p$ edges. We claim that
\begin{equation}\label{eq:identity}
 W\|u\|^2=\sum_Tw_T\,\Delta(T)^2+\sum_Nw_N\Bigl(\sum_ew_e\,u(e,N)\Bigr)^2 ,
\end{equation}
where $T$ runs over all sets of $p+1$ edges and $N$ over all sets of $p-1$ edges. To see this, expand the right side. The squared terms of the first sum give $\sum_Fw_Fu(F)^2\sum_{e\notin F}w_e$, and those of the second sum give $\sum_Fw_Fu(F)^2\sum_{e\in F}w_e$; together this is $W\|u\|^2$. The mixed terms belong to a set $N$ and a pair $\{e,g\}$ of edges not in $N$. If we order $T=N\cup\{e,g\}$ as $(e,g,N)$, then $\Delta(T)=u(g,N)-u(e,N)\pm\cdots$, so the mixed term in the first sum is $-2w_ew_gw_N\,u(e,N)u(g,N)$. The one in the second sum is $+2w_ew_gw_N\,u(e,N)u(g,N)$. This proves~\eqref{eq:identity}.

By~\eqref{eq:B} the second sum in~\eqref{eq:identity} is $0$, and by~\eqref{eq:A} the matchings $T$ contribute $0$ to the first sum. We claim that
\begin{equation}\label{eq:pairs}
 W\|u\|^2=\sum_Tw_T\,\Delta(T)^2\ \le\ \sum_N\sum_v\sum_{\{e,g\}}w_Nw_ew_g\bigl(u(g,N)-u(e,N)\bigr)^2 ,
\end{equation}
where $N$ runs over the sets of $p-1$ edges, $v$ over all points (rows, columns and jokers), and $\{e,g\}$ over the pairs of different edges at $v$. Consider a set $T$ that is not a matching.
\begin{itemize}[leftmargin=*,itemsep=1pt,topsep=2pt]
\item If $T$ contains exactly one conflict $\{e,g\}$, then only $T\setminus\{e\}$ and $T\setminus\{g\}$ can be matchings. With $N=T\setminus\{e,g\}$ we get $\Delta(T)^2=(u(g,N)-u(e,N))^2$. So $w_T\Delta(T)^2$ occurs on the right, once for each common end of $e$ and $g$.
\item Suppose that $T$ contains at least two conflicts and $\Delta(T)\ne0$. Then $T\setminus\{e\}$ is a matching for some $e\in T$. This $e$ belongs to all conflicts of $T$, and it is the only edge with this property, since two such edges would form the only conflict. So $\Delta(T)^2=u(T\setminus\{e\})^2$. For each conflict $\{e,g\}$ of $T$ take $N=T\setminus\{e,g\}$. Then $u(e,N)=0$, because $T\setminus\{g\}$ still contains a conflict, and $u(g,N)^2=\Delta(T)^2$. So $w_T\Delta(T)^2$ occurs on the right at least twice.
\end{itemize}
This proves~\eqref{eq:pairs}. For fixed $N$ and $v$, Lagrange's identity gives
\begin{equation}\label{eq:lagrange}
 \sum_{\{e,g\}}w_ew_g\bigl(u(g,N)-u(e,N)\bigr)^2=\ell(v)\sum_{e\ni v}w_e\,u(e,N)^2-\Bigl(\sum_{e\ni v}w_e\,u(e,N)\Bigr)^2 .
\end{equation}
We drop the last term of~\eqref{eq:lagrange} and sum over $v$ and $N$. By~\eqref{eq:two} an edge $e$ receives the factor $\sum_{v\in e}\ell(v)\le2$, and each set $F$ of $p$ edges arises from $p$ pairs $(e,N)$. So the right side of~\eqref{eq:pairs} is at most $2p\|u\|^2$, and therefore $W\le2p$. By~\eqref{eq:two} and the definitions of $d$ and $p$,
\begin{equation}\label{eq:final}
 0\ \ge\ \frac{W}{2}-p\ =\ \frac{hs}a+(a-k-1)-(s-1)\ =\ (a-h)\Bigl(1-\frac sa\Bigr)+(h-k)\ \ge\ 0 .
\end{equation}
Hence $k=h$, and as $a>h$ also $s=a$. So $h$ is an integer, $S=A$, $p=a-1$ and $d=a-h-1$. Moreover, equality holds throughout: the two sides of~\eqref{eq:pairs} are equal, all terms dropped from~\eqref{eq:lagrange} vanish, and $\sum_{v\in e}\ell(v)=2$ whenever $u(e,N)\ne0$ for some $N$.

\paragraph{Step 4: consequences of equality.} Call a matching $F$ of size $p$ \emph{active} if $u(F)\ne0$.
\begin{enumerate}[label=(E\arabic*),leftmargin=*,itemsep=1pt,topsep=2pt]
\item \emph{If $F$ is active, then no real edge has its two ends on two different edges of $F$.} Otherwise add this edge to $F$. The resulting set $T$ contains two conflicts, and $\Delta(T)=\pm u(F)\ne0$. So $w_T\Delta(T)^2>0$ is counted at least twice in~\eqref{eq:pairs}, and the inequality is strict.
\item \emph{$\sum_{e\ni v}w_eu(e,N)=0$ for every point $v$ and every set $N$ of $p-1$ edges.} The term dropped from~\eqref{eq:lagrange} is the square of this sum, and it vanishes.
\item \emph{If $e$ and $g$ are parallel real edges and $N\cup\{e\}$ is a matching of size $p$, then $u(e,N)=u(g,N)$.} The set $T=N\cup\{e,g\}$ has exactly one conflict, but it is counted twice in~\eqref{eq:pairs}, once for each common end. So $\Delta(T)=0$.
\end{enumerate}

\paragraph{Step 5: the squares.} Fix an active matching $F$. Let $e_i=y_iz_i$, $1\le i\le r$, be its real edges, with rows $y_i$ and columns $z_i$. As $F$ has $a-1$ edges, at most $d=a-h-1$ of them at jokers, we have $r\ge h$. Let $N_i=F\setminus\{e_i\}$. By (E3) the edges parallel to $e_i$ and $e_i$ itself contribute to the sum in (E2), for $v=y_i$ and $N=N_i$, non-zero terms of the same sign. So there is another edge at $y_i$, not parallel to $e_i$, with $u\ne0$. In other words, there is a column $z_i'\ne z_i$ and an edge $y_iz_i'$ such that $N_i\cup\{y_iz_i'\}$ is active. In the same way (E2) for $v=z_i$ gives a row $y_i'\ne y_i$ and an edge $y_i'z_i$ such that $N_i\cup\{y_i'z_i\}$ is active. The column $z_i'$ and the row $y_i'$ are not covered by $F$.

If $z_i'=z_j'$ for some $i\ne j$, then the edge $y_jz_j'$ has its ends on the two edges $y_iz_i'$ and $e_j$ of the active matching $N_i\cup\{y_iz_i'\}$, contrary to (E1). So $z_1',\dots,z_r'$ are distinct, and by symmetry so are $y_1',\dots,y_r'$. Hence $b\ge2r\ge2h$ and $c\ge2r\ge2h$, that is, $\lambda\le1$ and $\mu\le1$ in~\eqref{eq:loads}. Since $\lambda+\mu=2$, we get $\lambda=\mu=1$, $b=c=2h$ and $r=h$. The rows are exactly the $y_i$ and $y_i'$, and the columns are exactly the $z_i$ and $z_i'$.

Let $Q_i$ be the square with rows $y_i,y_i'$ and columns $z_i,z_i'$. We show that there is no edge of $G$ between a row of $Q_i$ and a column of $Q_j$ if $i\ne j$.
\begin{itemize}[leftmargin=*,itemsep=1pt,topsep=2pt]
\item An edge $y_iz_j$ would have its ends on the edges $e_i$ and $e_j$ of $F$.
\item An edge $y_iz_j'$ would have its ends on the edges $e_i$ and $y_jz_j'$ of the active matching $N_j\cup\{y_jz_j'\}$.
\item An edge $y_i'z_j$ would have its ends on the edges $y_i'z_i$ and $e_j$ of the active matching $N_i\cup\{y_i'z_i\}$.
\item Suppose that $g=y_i'z_j'$ is an edge. Then $T=F\cup\{g\}$ is a matching of size $p+1$. One of the terms of~\eqref{eq:A} for $T$ is $\pm u(F)\ne0$. So there is another non-zero term, and $T\setminus\{e\}$ is active for some $e\in F$. This matching contains $g$ and at least one of $e_i$ and $e_j$. If it contains $e_i$, then the edge $y_i'z_i$ has its ends on $g$ and $e_i$. If it contains $e_j$, then the edge $y_jz_j'$ has its ends on $e_j$ and $g$.
\end{itemize}
All four cases contradict (E1). So every edge of $G$ lies in one of the squares $Q_1,\dots,Q_h$. The cells $(y_i,z_i)$, $(y_i,z_i')$ and $(y_i',z_i)$ contain edges. As all rows and columns have load $1$, the total weights in the cells $(y_i',z_i')$ and $(y_i,z_i)$ are both equal to $1$ minus the weight in $(y_i',z_i)$. So the cell $(y_i',z_i')$ contains an edge, too. This proves Proposition~\ref{prop:squares}.\hfill\qedsymbol

\begin{remark}\label{rem:method}
The tools in this proof are known. The spaces $C_p$ form the chain complex of the matching complex of the graph with jokers. Step~1 is a chain version of the topological Hall theorem with a deficiency~\cite{AH2000,AB2006}; see also~\cite[Theorem~2.2]{ABBSZ2022}. The homological form of the topological Hall theorem is due to Meshulam~\cite{Meshulam2001} and is stated in~\cite[Proposition~1.6]{Meshulam2003}. The identity~\eqref{eq:identity} is the usual one for the Laplacian of a simplex, and it was used together with vector representations of graphs by Aharoni, Berger and Meshulam~\cite{ABM2005} to bound the connectivity of independence complexes of graphs. Without jokers, Steps~2 and~3 show the following for a bipartite multigraph with positive edge weights: if the reduced homology $\widetilde H_{p-1}$ of its matching complex with real coefficients is not $0$, then $p\ge W/D$, where $W$ is the total weight and $D$ the largest sum of the loads of the two ends of an edge. This is a weighted form of the degree-sum bound~\cite[Theorem~4.7]{ABJ2026}. We do not know of a treatment of the case of equality in this bound. For a neighbouring bound, in terms of the number of vertices and the maximum degree of a graph, the case of equality was characterised by Haxell and Wdowinski~\cite[Theorem~14]{HW2024}; see also~\cite{AHHS2015}.
\end{remark}

\section{The colours}\label{sec:colours}

We now study colourings of disjoint squares, without weights. A \emph{system} consists of $t\ge0$ disjoint squares, a finite set of colours, and for each cell of each square a non-empty set of colours, those \emph{available} in the cell. A cell can offer several colours and a colour can occur in several cells. For a set $U$ of squares let $N(U)$ be the set of colours available in the squares of $U$. A rainbow matching selects cells in different rows and columns, and distinct available colours for them. It uses at most two cells of each square, and if two, then the two cells of a diagonal.

We call the system \emph{critical} if it has no rainbow matching of size $t+1$ and
\begin{equation}\label{eq:strict}
 |N(U)|\ge|U|+1\qquad\text{for every non-empty set $U$ of squares.}
\end{equation}
By Hall's theorem and~\eqref{eq:strict}, a critical system has a rainbow matching with one edge in each square, so its largest rainbow matching has size exactly $t$. A non-empty set $U$ of squares is \emph{tight} if $|N(U)|=|U|+1$.

\begin{lemma}\label{lem:tight}
In a critical system the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt,topsep=2pt]
\item If distinct colours $x$ and $x'$ are available in the two cells of a diagonal of a square $Q$, one in each cell, then there is a tight set $U$ with $Q\notin U$ and $x,x'\in N(U)$.
\item If $U$ and $V$ are tight and $N(U)\cap N(V)\ne\varnothing$, then $U\cup V$ is tight, and $U\cap V$ is empty or tight.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If the other $t-1$ squares had distinct representatives among the colours other than $x,x'$, we would get a rainbow matching of size $t+1$. By Hall's theorem there is a non-empty set $U$ of squares with $Q\notin U$ and $|N(U)\setminus\{x,x'\}|\le|U|-1$. By~\eqref{eq:strict} this forces $|N(U)|=|U|+1$ and $x,x'\in N(U)$.

(ii) If $U\cap V=\varnothing$, then $|N(U\cup V)|\le(|U|+1)+(|V|+1)-1=|U\cup V|+1$, so $U\cup V$ is tight by~\eqref{eq:strict}. If $U\cap V\ne\varnothing$, then
\[
 |N(U\cap V)|+|N(U\cup V)|\le|N(U)|+|N(V)|=|U\cap V|+|U\cup V|+2 ,
\]
and by~\eqref{eq:strict} both $U\cap V$ and $U\cup V$ are tight.
\end{proof}

\begin{proposition}\label{prop:classes}
In a critical system the maximal tight sets are pairwise disjoint, have pairwise disjoint colour sets, and contain all squares.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:tight}(ii) two different maximal tight sets have no common colour. In particular they have no common square. Call the colour sets $N(U)$ of the maximal tight sets $U$, and all single colours that are in none of them, \emph{groups}. The groups partition the set of colours.

All colours available on one diagonal belong to the same group. Indeed, if $x$ is available in one cell of the diagonal and $x'\ne x$ in the other, then by Lemma~\ref{lem:tight}(i) some tight set, and hence some maximal tight set, has both among its colours. As no cell is empty, any two colours on the diagonal can be compared through a colour in the opposite cell.

Suppose that a square $Q$ is in no maximal tight set. By the previous paragraph the colours of $Q$ belong to at most two groups. Let $U$ consist of $Q$ and of all squares in the maximal tight sets, at most two, whose colour sets are among these groups. A group that comes from a tight set has one colour more than this set has squares, and a group that is a single colour comes with no squares. So $|N(U)|\le(|U|-1)+2=|U|+1$. By~\eqref{eq:strict} the set $U$ is tight. It contains $Q$ and is contained in a maximal tight set, a contradiction.
\end{proof}

\section{Proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:dip}}\label{sec:proofs}

We return to the coloured multigraph $G$ of Section~\ref{sec:grid}.

\begin{lemma}\label{lem:critical}
Suppose that $h$ is an integer and $G$ has no rainbow matching of size $h+1$. Then the squares of Proposition~\ref{prop:squares}, with the colours of the edges in their cells, form a critical system with $h$ squares.
\end{lemma}

\begin{proof}
The squares are full, so every cell offers a colour. A non-empty set $U$ of squares has total weight $2|U|$, since the rows have load $1$. All this weight is in colours of $N(U)$, which have load $2h/a$ each. So $|N(U)|\ge a|U|/h>|U|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $H$ be fractionally balanced with sides of sizes $a,b,c$. If $\nu(H)<\lceil h\rceil$, then Proposition~\ref{prop:squares} with $k=\lceil h\rceil-1<h$ gives $k=h$, a contradiction. This proves the lower bound.

Let $h$ be an integer and suppose that $\nu(H)=h$. By Proposition~\ref{prop:squares}, $b=c=2h$. By Lemma~\ref{lem:critical} and Proposition~\ref{prop:classes} the squares are partitioned into maximal tight sets with disjoint colour sets. Let $U$ be one of them and $q=|U|$. The squares of $U$ have total weight $2q$. This is also the total load of the $q+1$ colours in $N(U)$, since they occur in no other square. Hence
\[
 2q=(q+1)\cdot\frac{2h}a,\qquad\text{that is,}\qquad q(a-h)=h .
\]
So $a-h$ divides $h$. This proves the ``only if'' part and the last statement.

For the ``if'' part we recall the construction of~\cite[Theorem~1.7]{ABBSZ2022}. Let $b=c=2h$ and $h=q(a-h)$. Take $h$ disjoint squares and divide them into $a-h$ classes of $q$ squares. Give each square a private colour, with weight $\frac12$ in both cells of one diagonal, and give each class a common colour, with weight $\frac1{2q}$ in both cells of the other diagonal of each of its squares. There are $h+(a-h)=a$ colours, each of load $1$, and every row and column has load $\frac12+\frac1{2q}=\frac a{2h}$. So the hypergraph is fractionally balanced. The two cells of a diagonal have the same single colour, so a rainbow matching has at most one edge in each square, and $\nu\le h$. Figure~\ref{fig:squares}(a) is the case $a=6$, $h=3$, $q=1$.
\end{proof}

\begin{lemma}\label{lem:plusone}
$\bm(a,b,c+1)\le\bm(a,b,c)+1$ for all $a,b,c\ge1$.
\end{lemma}

\begin{proof}
Let $H$ have $\nu(H)=\bm(a,b,c)$ and a balanced function $f$ of total weight $c$, so that each vertex of $C$ has degree $1$. Add a vertex $z$ to $C$ and all edges $(x,y,z)$ with $x\in A$, $y\in B$, each of weight $1/(ab)$. Then $z$ has degree $1$, and all degrees in $A$ grow by $1/a$ and those in $B$ by $1/b$. So the new hypergraph is fractionally balanced. All new edges contain $z$, so $\nu$ grows by at most $1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:dip}]
Let $h\ge3$ and $b=c=2h$. Theorem~\ref{thm:main} gives $\bm(2h,2h,2h)=h$, since $h$ divides $h$. For $a=2h-1$ and $a=2h+1$ it gives $\bm(a,2h,2h)\ge h+1$, since neither $h-1$ nor $h+1$ divides $h$. By Lemma~\ref{lem:plusone}, $\bm(2h+1,2h,2h)\le h+1$.

It remains to show $\bm(2h-1,2h,2h)\le h+1$. Take $h$ disjoint squares and $2h-1$ colours, namely $x_1,\dots,x_h$ and $x_1',\dots,x_{h-1}'$. For $i<h$ put colour $x_i$ on one diagonal of the $i$th square and $x_i'$ on the other, with weight $\frac12$ in each cell. In the last square put colour $x_h$ with weight $\frac h{2h-1}$ in both cells of one diagonal. On the other diagonal put the colours $x_1,\dots,x_{h-1}$ in one cell and the colours $x_1',\dots,x_{h-1}'$ in the opposite cell, each with weight $\frac1{2h-1}$. The rows and columns of the last square have load $\frac h{2h-1}+\frac{h-1}{2h-1}=1$, like all others. Each colour has load $\frac{2h}{2h-1}$. So this is a fractionally balanced hypergraph. A matching has at most one edge in each of the first $h-1$ squares and at most two in the last one, so $\nu\le h+1$. The case $h=3$ is Figure~\ref{fig:squares}(b) and gives $\bm(6,6,5)=4$.
\end{proof}

\section{The trees}\label{sec:trees}

In this section we prove Theorem~\ref{thm:structure}. We say that a system \emph{has a tree structure} if condition (b) of the theorem holds for its squares and colours. For a critical system the trees are found by removing the squares one by one. Call a square $Q$ \emph{simple} if on each diagonal both cells offer the same single colour, and the colours $x\neq x'$ of the two diagonals are different.

\begin{lemma}\label{lem:simple}
Every critical system with $t\ge1$ squares has a simple square.
\end{lemma}

\begin{proof}
Call a square \emph{loose} if it has a diagonal on which two distinct colours can be chosen, one in each cell. If a square is not loose, then on each diagonal both cells offer the same single colour, and by~\eqref{eq:strict} for this one square the two colours differ. So a square that is not loose is simple.

If no square is loose we are done. Otherwise there is a tight set by Lemma~\ref{lem:tight}(i); let $U_0$ be an inclusion-minimal one. Suppose that some $Q\in U_0$ is loose. Lemma~\ref{lem:tight}(i) gives distinct colours $x,x'\in N(Q)\subseteq N(U_0)$ and a tight set $U$ with $Q\notin U$ and $x,x'\in N(U)$. If $U_0\cap U=\varnothing$, then $|N(U_0\cup U)|\le(|U_0|+1)+(|U|+1)-2=|U_0\cup U|$, which contradicts~\eqref{eq:strict}. If $U_0\cap U\ne\varnothing$, then $U_0\cap U$ is tight by Lemma~\ref{lem:tight}(ii). But it does not contain $Q$, so it is smaller than $U_0$, a contradiction. Hence all squares of $U_0$ are simple.
\end{proof}

Let $Q$ be a simple square with colours $x,x'$. The \emph{contraction} at $Q$ deletes $Q$ and replaces $x$ and $x'$ by one new colour $\overline{xx'}$, which is available wherever $x$ or $x'$ was. The colour $\overline{xx'}$ is kept even if it is available nowhere.

\begin{lemma}\label{lem:contract}
Contracting a simple square turns a critical system with $t$ squares into a critical system with $t-1$ squares.
\end{lemma}

\begin{proof}
Let $U$ be a non-empty set of squares with $Q\notin U$. If $N(U)$ does not contain both $x$ and $x'$, the number of colours of $U$ is unchanged. If it does, then $N(U)=N(U\cup\{Q\})$ has at least $|U|+2$ elements, and at least $|U|+1$ after $x$ and $x'$ are identified. So~\eqref{eq:strict} holds in the new system. If it had a rainbow matching of size $t$, we could replace $\overline{xx'}$, if it is used, by $x$ or $x'$, whichever was available in that cell. Then at most one of $x,x'$ is used, and we can add an edge of $Q$ with the other one. This is a rainbow matching of size $t+1$ in the original system, a contradiction.
\end{proof}

\begin{lemma}\label{lem:tree}
Every critical system has a tree structure.
\end{lemma}

\begin{proof}
We use induction on the number $t$ of squares. For $t=0$ every colour is a tree with one node. For $t\ge1$ take a simple square $Q$ with colours $x,x'$, and a tree structure of the system obtained by contraction at $Q$. In it, replace the leaf $\overline{xx'}$ by an inner node $Q$ whose children are the leaves $x$ and $x'$. The condition holds for $Q$. For the other squares it is inherited, since the leaves $x$ and $x'$ are now below exactly those nodes that $\overline{xx'}$ was below.
\end{proof}

The trees make it easy to choose cells.

\begin{lemma}\label{lem:choose}
Let a system with a tree structure be given. In each square let a set of cells be prescribed that contains at least one cell of each diagonal, and let $x_0$ be a colour. Then there is a rainbow matching that consists of one prescribed cell in each square and does not use $x_0$.
\end{lemma}

\begin{proof}
The squares in different trees have no common colours, so it is enough to prove this for one tree and a leaf $x_0$ of it; for the other trees take any leaf. We use induction on the number of squares in the tree. If there is none, there is nothing to choose. Let $Q$ be the root, let $L$ and $R$ be the trees below its two children, and let $x_0$ be a leaf of $L$, say. Choose a prescribed cell of $Q$ on the diagonal that belongs to $R$, and a colour $x$ available in it; $x$ is a leaf of $R$. Now apply induction to $L$ with the leaf $x_0$ and to $R$ with the leaf $x$. The squares in $L$ use only leaves of $L$, those in $R$ only leaves of $R$. So all chosen colours are distinct and different from $x_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:structure}]
\emph{Necessity.} Let $\nu(H)=h$. Apply Section~\ref{sec:grid}, Proposition~\ref{prop:squares} and Lemma~\ref{lem:critical} to the hypergraph $H^+$ of the edges of positive weight for some balanced function; $\nu(H^+)\le h$. This gives $h$ disjoint full squares that contain all edges of positive weight and form a critical system. By Lemma~\ref{lem:tree} this system has a tree structure.

Suppose that $H$ has an edge $(x_0,y,z)$, of weight zero, whose row $y$ belongs to a square $Q$ and whose column $z$ belongs to a different square $Q'$. In $Q$ prescribe the two cells that are not in row $y$, in $Q'$ the two cells that are not in column $z$, and in all other squares all four cells. Two cells of a square in the same row or in the same column lie on different diagonals. So Lemma~\ref{lem:choose} gives a rainbow matching of size $h$ that avoids $x_0$, $y$ and $z$. Together with $(x_0,y,z)$ this is a matching of size $h+1$ in $H$, a contradiction. This proves (a).

Now consider the same $h$ squares with the colours of all edges of $H$, including those of weight zero. Since the sets of available colours have only grown,~\eqref{eq:strict} still holds, and there is no rainbow matching of size $h+1$ because $\nu(H)=h$. So this system is critical, and Lemma~\ref{lem:tree} gives (b).

\emph{Sufficiency.} Let (a) and (b) hold. By Theorem~\ref{thm:main}, $\nu(H)\ge h$. Let $M$ be a matching in $H$. For a node $v$ of one of the trees let $s(v)$ be the number of squares below $v$, including $v$ if it is a square, and $m(v)$ the number of edges of $M$ that lie in these squares. There are $s(v)+1$ leaves below $v$, and all edges counted by $m(v)$ have their colours among them. We show $m(v)\le s(v)$ by induction. For a leaf both numbers are $0$. Let $v=Q$ be a square with children $v'$ and $v''$. If $M$ has at most one edge in $Q$, then $m(v)\le1+s(v')+s(v'')=s(v)$. Otherwise $M$ has two edges in $Q$. They lie on one diagonal, and their two different colours are leaves below one child, say $v'$. The edges counted by $m(v')$ have distinct colours among the $s(v')+1$ leaves below $v'$, and two of these leaves are already used in $Q$. So $m(v')\le s(v')+1-2$, and $m(v)\le2+(s(v')-1)+s(v'')=s(v)$. Summing over the roots of all trees we get $|M|\le h$.

\emph{The numbers.} A binary tree with $q$ inner nodes has $q+1$ leaves, so there are $a-h$ trees. Take a balanced function of total weight $2h$. The colours of a tree with $q$ squares occur only in these squares and no other colours occur there. So $2q=(q+1)\cdot2h/a$, which gives $q=h/(a-h)$. Finally, the edges of positive weight fill all cells of the $h$ squares of Proposition~\ref{prop:squares}. Consider any division as in (a), and let $Q_0$ be one of these full squares, with rows $y,y'$ and columns $z,z'$. The cells $(y,z)$ and $(y,z')$ lie in the square of the division that contains the row $y$, so this square contains both columns $z$ and $z'$; it also contains the row $y'$, because of the cell $(y',z)$. So it is $Q_0$. Hence the division in (a) is unique, and no cell of its squares is empty.
\end{proof}

\section{Two cakes}\label{sec:cake}

We now prove Theorem~\ref{thm:cake}. The first step is a version of the proof of~\cite[Theorem~6.8]{ABBSZ2022} in which the degrees of the pieces are prescribed. It is an immediate consequence of the theorem of Komiya~\cite[Theorem~2]{Komiya1994}, in the form of~\cite[Theorem~6.9]{ABBSZ2022}, because that theorem allows an arbitrary target point. We identify a pair $(j,k)$ of pieces with the vertex $(\mathbf e_j,\mathbf e_k)$ of $P=\Delta_{b-1}\times\Delta_{c-1}$, where $\mathbf e_j$ and $\mathbf e_k$ are unit vectors, and let $X^i_{jk}\subseteq P$ be the set of cuts for which $(j,k)$ is acceptable to person $i$.

\begin{lemma}\label{lem:target}
Let $n$ people satisfy \textup{(i)} and \textup{(ii)}, and let $(\beta,\gamma)\in P$. Then there are a cut $\kappa\in P$ and weights $w_{ijk}\ge0$ such that $w_{ijk}>0$ only if $(j,k)$ is acceptable to $i$ at the cut $\kappa$, and
\[
 \sum_{j,k}w_{ijk}=\tfrac1n\ \text{ for all }i,\qquad \sum_{i,k}w_{ijk}=\beta_j\ \text{ for all }j,\qquad \sum_{i,j}w_{ijk}=\gamma_k\ \text{ for all }k .
\]
\end{lemma}

\begin{proof}
Let $D=\Delta_{n-1}$ have the vertices $\mathbf d_1,\dots,\mathbf d_n$, and let $R=D\times P$. For the vertex $v=(\mathbf d_i,\mathbf e_j,\mathbf e_k)$ of $R$ put
\[
 K_v=\{\xi\in D:\xi_i\ge\tfrac1n\}\times X^i_{jk},
\]
which is a closed set by (i), and put $K_\sigma=\varnothing$ for all other faces $\sigma$ of $R$. We check the covering condition of~\cite[Theorem~6.9]{ABBSZ2022}: every face $\sigma$ is contained in the union of the sets $K_\tau$ over the faces $\tau$ of $\sigma$. Let $(\xi,\kappa)\in\sigma$, with $\kappa=(\kappa',\kappa'')$. Choose $i$ with $\xi_i\ge\frac1n$, which exists because the coordinates of $\xi$ sum to $1$, and by (ii) a pair $(j,k)$ of non-empty pieces acceptable to $i$ at $\kappa$. Since $\xi_i$, $\kappa'_j$ and $\kappa''_k$ are positive, $v=(\mathbf d_i,\mathbf e_j,\mathbf e_k)$ is a vertex of the smallest face containing $(\xi,\kappa)$, hence of $\sigma$, and $(\xi,\kappa)\in K_v$.

The theorem allows us to choose a point $y_\sigma$ in each face $\sigma$. For $R$ itself we take $y_R=\bigl((\frac1n,\dots,\frac1n),\beta,\gamma\bigr)$. For a vertex $v$ necessarily $y_v=v$, and for the remaining faces we take any point. The theorem then gives a set $Z$ of faces such that the sets $K_\sigma$ with $\sigma\in Z$ have a common point $(\xi,\kappa)$ and $y_R$ is a convex combination of the points $y_\sigma$ with $\sigma\in Z$. As the sets $K_\sigma$ with $\sigma\in Z$ are not empty, $Z$ consists of vertices. The coefficients of the convex combination are the weights $w_{ijk}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cake}]
Let $h=n-1\ge2$. Clearly $\ad(n;2h,2h)\le n$. Suppose that for some system of preferences with (i) and (ii) there is no cut for which all $n$ people can be satisfied. For small $\alpha>0$ apply Lemma~\ref{lem:target} with $b=c=2h$ and the following degrees. All pieces of the first cake have degree $\frac1{2h}$. In the second cake the first piece has degree $\frac1{2h}+\alpha$, the second and the third piece have degree $\frac1{2h}-\frac\alpha2$, and the others have degree $\frac1{2h}$. (There are $2h\ge4$ pieces.) Let $\kappa$ be the cut and $w^{(\alpha)}$ the weights obtained, and let $H$ be the hypergraph of all triples $(i,j,k)$ such that $(j,k)$ is acceptable to $i$ at the cut $\kappa$. By assumption $\nu(H)\le n-1=h$. There are finitely many hypergraphs, so one and the same $H$ occurs for a sequence of values $\alpha\to0$, and after passing to a subsequence the weights $w^{(\alpha)}$ converge to weights $w^{(0)}$ on $H$. All degrees of $w^{(0)}$ on one side are equal, so $w^{(0)}$ is a balanced function and $H$ is fractionally balanced. Its sides have sizes $h+1,2h,2h$, so $\nu(H)=h$ by Theorem~\ref{thm:main}, and by Theorem~\ref{thm:structure}(a) all edges of $H$ lie in $h$ disjoint squares. This includes the edges whose weight tends to $0$.

Take one value $\alpha$ of the sequence and the square that contains the first piece of the second cake. Its total weight under $w^{(\alpha)}$ is the sum of the degrees of its two pieces of the first cake, which is $\frac1h$. It is also the sum of the degrees of its two pieces of the second cake, which is at least $(\frac1{2h}+\alpha)+(\frac1{2h}-\frac\alpha2)>\frac1h$. This is a contradiction.
\end{proof}

\section{Open problems}\label{sec:open}

\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \emph{The value of $\bm(h+r,2h,2h)$ when $r$ does not divide $h$.} Theorem~\ref{thm:main} gives at least $h+1$. For $r<h$ write $h=qr+s$ with $0<s<r$. In Appendix~\ref{app:upper} we show
\begin{equation}\label{eq:upper}
 h+1\ \le\ \bm(h+r,2h,2h)\ \le\ h+\Bigl\lceil\frac{\min(s,r-s)}{q+1}\Bigr\rceil .
\end{equation}
This gives the exact value for all $h\le8$ and $r<h$. For comparison, \cite[Theorem~1.7]{ABBSZ2022} gives $\bm(h+r,2h,2h)\le h+\lfloor r/2\rfloor$. The upper bound in~\eqref{eq:upper} is never larger, because $\min(s,r-s)\le\lfloor r/2\rfloor$, and it is smaller, for example, for $(h,r)=(5,4)$. The upper bound is not always best possible: the first case that it leaves open is $(15,18,18)$, where it gives $11$, but an explicit weighting in Appendix~\ref{app:upper} shows $\bm(15,18,18)=10$.
\item \emph{How far can $\bm$ drop?} By Lemma~\ref{lem:plusone}, $\bm$ increases by at most $1$ when a side grows by $1$. All drops that we know are drops by $1$. Can $\bm$ drop by $2$ or more when a side grows by $1$?
\item \emph{General sizes.} When $h=bc/(b+c)$ is an integer, Theorem~\ref{thm:main} characterises $\bm(a,b,c)=h$. For which triples with $a>h$ is $\bm(a,b,c)=\lceil h\rceil$ when $h$ is not an integer?
\item \emph{Two equal sides.} The value of $\bm(n,n,2n)$ is known only to lie, asymptotically, between $2n/3$ and $4n/5$~\cite[Section~1]{ABBSZ2022}, and it is conjectured there that $\bm\bigl(n,n,\binom n2+1\bigr)\ge n$ for $n\ge4$~\cite[Conjecture~1.10]{ABBSZ2022}. Theorem~\ref{thm:main} does not settle either question.
\item \emph{Fewer pieces.} What is the smallest $k$ with $\ad(n;k,k)=n$? Theorem~\ref{thm:cake} shows $k\le2n-2$ for $n\ge3$. For $n=3$ the answer is $k=4$, since $\ad$ is monotone in the numbers of pieces~\cite[Proposition~10.1]{ABBSZ2022} and $\ad(3;3,4)<3$.
\end{enumerate}

\section*{Data and code availability}
The clauses, unsatisfiability proofs, examples and checking programs described in Appendix~\ref{sec:computer} are available at \href{https://doi.org/\zenododoi}{https://doi.org/\zenododoi}.

\section*{Declaration of generative AI use}
Y.-F. Wu formulated the questions studied in this paper. From October to December 2026 the authors used GPT-6.3 (Astra; OpenAI), accessed through the Codex CLI, as a research tool to assist in exploring and deriving the arguments. In the same period they used Claude (Anthropic; mainly Claude Opus 5.5, with partial use of Claude Opus 5.6, Claude Fable and Claude Sonnet) to assist with independent checking of the derivations, with literature searches, and with drafting and language editing. The programs for the computer checks described in Appendix~\ref{sec:computer} were written by Y.-F. Wu; Claude was used to debug them, to tidy the code and to complete parts of it. The authors reworked the candidate derivations into the proofs given here. The proofs were checked line by line in separate passes, independently of how they had been derived, and the examples and small cases were verified with independently written programs. Y.-F. Wu has read and checked the proofs. W.-S. Yao took part in the derivations and in the discussion of the ideas, revised the manuscript and checked the results. The mathematical statements, the selection and organisation of the arguments, and the final text were reviewed and approved by the authors, who take full responsibility for the content of the paper. No AI tool is an author.

\section*{Declaration of competing interest}
The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\begingroup\small
\bibliographystyle{plain}
\bibliography{refs}
\endgroup

\appendix
\makeatletter
\renewcommand{\@seccntformat}[1]{\appendixname~\csname the#1\endcsname.\quad}
\makeatother
\section{Upper bounds when \texorpdfstring{$r$}{r} does not divide \texorpdfstring{$h$}{h}}\label{app:upper}

We prove the upper bound in~\eqref{eq:upper}. Let $0<r<h$, $h=qr+s$ with $0<s<r$, and $a=h+r$. We give two weightings on $h$ disjoint squares in which every colour has load $1$ and every row and column has load $\frac{a}{2h}=\frac12+\frac r{2h}$. ``Putting weight $w$ on a diagonal'' means weight $w/2$ in each of its two cells. A square whose diagonals carry weights $1$ and $r/h$ has the required loads.

\emph{First weighting, giving $h+\lceil s/(q+1)\rceil$.} Let $k=\lceil s/(q+1)\rceil$. Reserve $k$ squares. Divide the other $h-k$ squares into $r+k$ classes of at most $q$ squares each, some of them possibly empty; this is possible since $(r+k)q\ge h-k$. Each of the $h-k$ squares gets a private colour with weight $1$ on one diagonal, and the colour of its class with weight $r/h$ on the other. There are $(h-k)+(r+k)=a$ colours. The colour of a class with $t\le q$ squares still lacks weight $1-tr/h\ge0$. The total lack is $(r+k)-(h-k)\frac rh=k\bigl(1+\frac rh\bigr)$, which is what the $k$ reserved squares need. Spread the missing weight of each class colour evenly over all $4k$ cells of the reserved squares. A rainbow matching has at most one edge in an ordinary square and at most two in a reserved one, so $\nu\le(h-k)+2k=h+k$.

\emph{Second weighting, giving $h+\lceil(r-s)/(q+1)\rceil$.} Let $k=\lceil(r-s)/(q+1)\rceil$; then $1\le k<r$. Divide the $h$ squares into $r-k$ classes of at least $q+1$ squares each, which is possible since $(r-k)(q+1)\le r(q+1)-(r-s)=h$. Each square gets a private colour with weight $1$ on one diagonal. On the other diagonal of each square of a class with $t$ squares, put the class colour with weight $1/t$, and divide the remaining weight $\frac rh-\frac1t$, which is positive since $t\ge q+1>h/r$, equally among $k$ further colours that are the same for all squares. The number of colours is $h+(r-k)+k=a$. The $k$ common colours receive total weight $h\cdot\frac rh-(r-k)=k$, so each has load $1$. A rainbow matching contains at most $k$ edges with common colours. The other edges lie on diagonals with a single remaining colour, so there is at most one of them in each square. Hence $\nu\le h+k$.

If $\min(s,r-s)\ge q+2\ge3$, then $s\ge3$, $r\ge6$ and $h=qr+s\ge9$. So for $h\le8$ the bounds in~\eqref{eq:upper} agree, and for $h=9$ they differ only for $r=6$.

\emph{The sizes $(15,18,18)$.} Here $h=9$ and $r=6$, and Theorem~\ref{thm:main} gives $\bm(15,18,18)\ge10$, since $6$ does not divide $9$. For the upper bound we use five squares on the rows and columns $1,\dots,10$, and for $i=1,\dots,5$ the row $y_i$ and the column $z_i$ with number $10+i$. Three rows $y^1,y^2,y^3$ and three columns $z^1,z^2,z^3$ remain. The colours are $x_i,x_i',x_i''$ for $i=1,\dots,5$. The edges and weights are as follows.
\begin{itemize}[leftmargin=*,itemsep=1pt,topsep=2pt]
\item In the $i$th square, $x_i$ has weight $\frac12$ in both cells of one diagonal and $x_i'$ has weight $\frac13$ in both cells of the other.
\item The edge $(x_i',y_i,z_i)$ has weight $\frac13$.
\item The edges $(x_i'',y_i,z^j)$ and $(x_i'',y^j,z_i)$ have weight $\frac16$, for $j=1,2,3$.
\end{itemize}
Every colour has load $1$, and every row and column has load $\frac56$. A matching has at most one edge in each square, and at most one edge among those of the last two kinds with a given $i$, since any two of these share $x_i''$, $y_i$ or $z_i$. So $\nu\le10$, and $\bm(15,18,18)=10$.

\section{Checks by computer}\label{sec:computer}

The proofs in this paper do not depend on a computation. As an independent cross-check, three values were confirmed in a different way, namely $\bm(3,4,5)=3$, $\bm(6,6,5)=4$ and $\bm(4,6,7)=4$.
For fixed sizes and $k\ge1$ take one Boolean variable for each triple of $A\times B\times C$, and the clauses that forbid $k+1$ pairwise disjoint edges. If $H$ is fractionally balanced and rational numbers $\alpha_x,\beta_y,\gamma_z$ satisfy $\frac1a\sum_x\alpha_x+\frac1b\sum_y\beta_y+\frac1c\sum_z\gamma_z>0$, then some edge has $\alpha_x+\beta_y+\gamma_z>0$, because the average of this sum with respect to a balanced function is positive. So each choice of $\alpha,\beta,\gamma$ gives a further clause that holds for $H$. If finitely many of these clauses together with the first ones are unsatisfiable, then $\bm(a,b,c)\ge k+1$. For $(3,4,5)$ this was done with $k=2$. For the other two sizes the cases $\nu(H)=1,2,3$ were treated separately, and a maximum matching was placed on the diagonal by renaming the vertices.

The satisfiability (SAT) solver CaDiCaL, version 3.1.1~\cite{CaDiCaL2026}, found the seven formulas unsatisfiable and produced a proof in the LRAT format for each of them. All seven proofs were accepted by a short checker written for this purpose and by the checker cake\_lpr (commit \texttt{2f20b14}), whose correctness has been formally proved by its authors~\cite{THM2023}. A separate program recomputes every clause in exact arithmetic. The complete check takes about six minutes and $6.2$\,GB of memory. The argument that leads from balanced hypergraphs to the clauses, and the program that checks the clauses, have not been formally verified. The upper bounds are trivial for $(3,4,5)$ and $(4,6,7)$, and for $(5,6,6)$ they come from explicit examples. The degrees and matching numbers of the examples in this paper were also checked in exact arithmetic, those of the families for $h\le7$.

\end{document}